\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{The sharp tetrahedral Crouzeix--Raviart interpolation constant: an analytic thin-star estimate and exact polynomial certificates}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $C(K)$ be the best $L^2$ gradient-norm constant for real $H^1(K)$ functions on a nondegenerate tetrahedron with zero trace integral on each of its four faces, with $h$ the Euclidean diameter. We establish the strict bound $C(K)<h/(2\pi)$ for every such tetrahedron and the sharp supremum $\sup_K C(K)/h=1/(2\pi)$. An analytic slicing estimate covers all sufficiently narrow unit stars, including arbitrarily flat opposite faces. The complementary star region is covered by 66 rational reference certificates and exact affine comparison; a separate simplex-moment method supplies both the required enriched estimate on these references and a sufficient global unit-path bound. This replaces the two numerical bounds originally imported from Jia and Liu without asserting reproduction of their numerical eigensolves. For collapsing unit stars with centroid deficit $\delta=1-|b|^2$, we obtain the uniform expansion $2\pi C(K)=1-3\delta/8+O(\delta^2)$; for arbitrary diameter-one tetrahedra approach to sharpness occurs precisely when the minimum face diameter tends to zero. The finite checks use exact rational or integer arithmetic. No flat tetrahedron is assigned a constant. The Lean companion checks specified scalar and algebraic statements, not the full theorem.
\end{abstract}

\section{Question, scope and proof organization}
Jia and Liu (JL) explicitly leave the exact three-dimensional Crouzeix--Raviart interpolation supremum open in their concluding remarks~\cite[\S7, p.~17]{jl}. Their Theorem~3 and collapsing family (23) already give the lower endpoint $1/(2\pi)$. Their Proposition~2 reduces the problem to unit-edge trees, and Theorems~4 and~6 give affine Gram comparisons. We use these established ideas, with direct geometric arguments below. JL's equation~(64) on p.~16 separately brackets the limiting small-angle supremum. The face conditions here are four \emph{separate} zero trace integrals. A single total boundary mean or a constraint on just one face is not equivalent. The error constant is defined only on positive-volume tetrahedra.

The frozen candidate proof initially invoked JL Theorem~7 (p.~15, unit paths) and Theorem~8 (p.~17, the enriched space that also imposes a zero cell integral). An independent AI-assisted mathematical and computational review supplied a different moment argument proving precisely the bounds needed, without using JL's numerical claims. We present that route as the main proof, retaining the 66 exact star polynomial pairs, affine covering, narrow-star estimates and uniform asymptotic. Our proof uses residual coercivity and polynomial tail estimates to control all $H^1$ functions beyond the finite polynomial spaces. The prior private research question and asymptotic refinement are documented in frozen records, not independently timestamped preregistrations.
\section{Geometric reduction, narrow stars, and the star certificates}
\subsection{Statement and geometric reduction}\label{statement-and-geometric-reduction}

Let \(K\) be a nondegenerate Euclidean tetrahedron of diameter \(h\), and \(V(K)\) the real \(H^1(K)\) functions with trace integral zero on each face. Write \(C(K)\) for the supremum of \(\|u\|_2/\|\nabla u\|_2\) over nonzero \(u\in V(K)\). Then

\[C(K)<h/(2\pi),\qquad \sup_K C(K)/h=1/(2\pi).\]

In particular the inequality in the question holds. The CR interpolation error ranges over exactly \(V(K)\), since the interpolant preserves face means and vanishes on \(V(K)\).

Normalize \(h=1\). Under an invertible linear map \(P\), normalized face means pull back unchanged, since the surface Jacobian is constant on each face. The energy in normalized volume transforms via \(P^{-T}\) on gradients. In particular, stretching in one direction by a factor at least one cannot decrease \(C\). If the unit edges fail to span three dimensions, stretch in a direction perpendicular to all of them until a new edge reaches length one. Such an edge exists since all edges together span space. It adds a new independent direction, so repetition terminates. Three independent unit edges form a tree and hence a star or a path. This reduction is JL Proposition 2. The independent moment method and path cover proved below give \(C^2\le1000/39479<1/(4\pi^2)\) for every unit path. It remains to treat all stars.

Translate the apex to 0, with other vertices \(p_1,p_2,p_3\) of length one. Set \[b=(p_1+p_2+p_3)/3,\quad d_i=p_i-b,\quad
\delta=1-|b|^2=\tfrac13\sum_i |d_i|^2
=\tfrac19\sum_{i<j}|p_i-p_j|^2>0.\] The following analytic argument handles \(\delta\le 1/60\) without any assumption on the shape of the opposite triangle. The rest is covered by the reference residual and star-cover arguments below.

\subsection{Uniform slicing estimate}\label{uniform-slicing-estimate}

Below, \(Y\) is uniform in area on the triangular face \(F\) opposite 0, and \(E\) denotes its expectation. For a function evaluated at \(tY\), use the measure \(t^2\,dt\) on \(0<t<1\), writing \(\|\cdot\|_t\) for the corresponding norm. Combining this with \(E\) gives volume integration up to a single common factor. For smooth \(u\in V(K)\) define \[v(t,Y)=\nabla u(tY),\quad a(t)=Ev,\quad f(t)=Eu(tY),\quad e=b/|b|,\] \[X=\|e\cdot a\|_t,\qquad U=\|a-(e\cdot a)e\|_t,\qquad
Z^2=\int_0^1 t^2 E|v-a|^2\,dt.\] Thus energy in this normalization is \(X^2+U^2+Z^2\). The face constraints give \(f(1)=0\) and \(\int_0^1 t^2a\,dt=0\), the latter by integrating each partial derivative and using constant face normals. Smooth functions with these constraints are dense. Approximate in \(H^1\) by smooth functions and subtract their affine CR interpolants, which tend to zero by trace continuity and unisolvence of the four face means.

The barycentric coordinates of \(Y\) have second moments \(1/6\) on the diagonal and \(1/12\) elsewhere, by integrating on a reference triangle. Hence \(EY=b\) and \[E[(Y-b)(Y-b)^T]=\tfrac1{12}\sum_i d_i d_i^T,\qquad E|Y-b|^2=\delta/4.\] Differentiating the mean gives \[f'=b\cdot a+B,\qquad B=E[(Y-b)\cdot(v-a)],\qquad \|B\|_t\le \sqrt\delta\,Z/2.\] Apply periodic Wirtinger with the mean removed on \([0,1]\) to \(w=tf\), whose endpoints both vanish. The identity \(\int |w'|^2=\int t^2|f'|^2\) follows by integrating \((tf^2)'\). Moreover \(\int w=-\frac12\int t^2 f'=-\frac12\int t^2B\). Since \(\int t^2=1/3\), this yields \[4\pi^2\|f\|_t^2
\le (\sqrt{1-\delta}\,X+\sqrt\delta\,Z/2)^2+\pi^2\delta Z^2/12.\tag{1}\]

For angular variation, subtract the affine part \(t a\cdot(Y-b)\) from \(u(tY)-f(t)\). This leaves a mean-zero function on \(F\) with tangential gradient the orthogonal projection of \(t(v-a)\). By the classical Payne--Weinberger inequality on a convex planar region its RMS is at most \(t\,\operatorname{diam}(F)(E|v-a|^2)^{1/2}/\pi\). Each squared edge length is bounded by \(2\sum_i|d_i|^2=6\delta\). For the affine part, \(\sum_i d_i=0\) implies \(|d_i|^2\le 2\delta\) by Cauchy--Schwarz applied to the other two vectors. Thus \(2b\cdot d_i=\delta-|d_i|^2\) implies \(|e\cdot d_i|\le\delta/(2\sqrt{1-\delta})\). The covariance formula above bounds the longitudinal standard deviation by \(\delta/(4\sqrt{1-\delta})\) and any transverse one by \(\sqrt\delta/2\). Use the triangle inequality in the joint norm and \(t\le1\) to obtain \[4\pi^2\int_0^1 t^2 E|u(tY)-f(t)|^2\,dt
\le\left(\frac{\pi\delta X}{2\sqrt{1-\delta}}+\pi\sqrt\delta\,U+2\sqrt{6\delta}\,Z\right)^2.\tag{2}\]

\subsection{Closing the narrow-star estimate}\label{closing-the-narrow-star-estimate}

The left sides add to the desired mass times \(4\pi^2\). Put \(x=\sqrt\delta X\), \(y=U\), \(z=Z\). Subtracting the right side of (1) from the energy leaves at least \[x^2+y^2+0.98z^2-xz,\] since \(\delta(1/4+\pi^2/12)<0.02\) and \(\sqrt{1-\delta}\le1\). The right side of (2) is at most \((0.21x+0.41y+0.64z)^2\), by \(\pi^2<10\) and \(\delta\le1/60\). The squared dual norm of this linear functional for the preceding positive definite quadratic form is \[0.41^2+\frac{0.98(0.21)^2+0.21(0.64)+(0.64)^2}{0.98-1/4}
=709931/730000<1.\] Cauchy--Schwarz in this quadratic form proves a strict bound, with a positive margin relative to energy for each fixed \(\delta>0\). The density argument preserves that margin. This completes the estimate up to and including the cutoff. The uniform asymptotic in the later section follows from these same inequalities.

\subsection{Star reference residual proof}\label{star-reference-residual-proof}

Use normalized volume averages \(\langle\cdot\rangle\) and their \(L^2\) norm. On each of the 66 reference stars, the independent moment certificate established below gives \[\|w\|\le c\|\nabla w\|,\qquad c=297/2000=0.1485,\] for \(w\in V(K)\) with zero cell average. This is the needed estimate only on the reference shapes, not a theorem for the full enriched star family. Fix \(\alpha>0\), \(\beta=1-\alpha c^2>0\) and the bilinear form \[B(u,w)=\langle\nabla u\cdot\nabla w-\alpha uw\rangle.\] Take a polynomial \(v\in V(K)\) with nonzero volume mean and a vector polynomial \(Q\) with constant normal component separately on each face. Put \[R=\|\nabla v-Q\|^2,\quad D=\|\operatorname{div}Q+\alpha v-\langle\operatorname{div}Q+\alpha v\rangle\|^2.\] It suffices that \[2(R+c^2D)<\beta B(v,v).\tag{3}\] Indeed decompose \(u=s v+w\) with \(s=\langle u\rangle/\langle v\rangle\). Then \(B(w,w)\ge\beta\|\nabla w\|^2\). Integration by parts against \(w\) has zero boundary term by the flux condition, and any constant times \(w\) integrates to zero. Thus \[|B(v,w)|\le(\sqrt R+c\sqrt D)\|\nabla w\|\le\sqrt{2(R+c^2D)}\,\|\nabla w\|.\] Condition (3) makes the resulting lower quadratic form for \(B(u,u)\) in \(|s|,\|\nabla w\|\) positive definite. In particular \(C(K)^2\le 1/\alpha\). This step controls the entire infinite-dimensional space.

\subsection{Exact reference certificates}\label{exact-reference-certificates}

A unit star has matrix \(P=[p_1\ p_2\ p_3]\) and Gram matrix \(G=P^TP\). In input/cert.json each record gives three off-diagonal entries in order 12,13,23 divided by 10000, with diagonal one. The checker verifies positive definiteness and off-diagonals at least \(1/2\), so each matrix defines a nondegenerate unit star. The field alpha in the file is divided by 1000.

Use the reference simplex \(\xi_i\ge0\), \(\sum_{i=1}^3\xi_i\le1\), \(\xi_0=1-\sum\xi_i\). The v array is a degree-6 Bernstein polynomial \(v(P\xi)\) and the three q arrays are degree-7 Bernstein polynomials for \(q(\xi)=P^{-1}Q(P\xi)\). The multi-indices \((i_0,i_1,i_2,i_3)\) sum to the degree and are in increasing lexicographic order. The basis functions are \(B_I^n=n!\xi^I/I!\). All coefficients are integers, with a common scale immaterial to (3). Face means vanish iff the sums of coefficients for \(i_j=0\) vanish for every \(j\). The volume mean is their all-coefficient average. Constancy of \(q_j\) on \(\xi_j=0\) for \(j=1,2,3\) and of \(\sum q_j\) on \(\xi_0=0\) is equivalent to the normal requirement, since physical normals are proportional to transformed reference normals \(P^{-T}n\).

The squared gradient uses \(G^{-1}\), flux norm uses \(G\), and \(\operatorname{div}_x Q=\operatorname{div}_\xi q\) by invariance of trace. Normalized integration is unchanged. In code/verify.py the derivative coefficients are \(n(v_{I+e_j}-v_{I+e_0})\) at degree \(n-1\). The normalized product integral is \[\langle B_I^n B_J^n\rangle=\frac{\prod_{k=0}^3\binom{i_k+j_k}{i_k}}{\binom{2n}{n}\binom{2n+3}{3}}.\] This follows from the simplex monomial integral. The checker uses \(R=\|\nabla v\|^2+\|Q\|^2+2\langle v\operatorname{div}Q\rangle\). Independently code/independent.py substitutes for \(\xi_0\), differentiates in ordinary monomials, integrates face restrictions, and computes \(R\) directly with \(G^{-1}\) acting on \(\nabla_\xi v-Gq\). Both checkers give identical exact values for all 66 witnesses. The largest ratio of the left to right sides in (3) is below 0.228.

\subsection{Exact star covering argument}\label{exact-star-covering-argument}

Set \(L=39479/1000>4\pi^2\), using \(\pi<355/113\). A target unit star has Gram matrix \(H\) with off-diagonal entries \(1-x,1-y,1-z\). Relabel the three endpoints to arrange \(0\le x\le y\le z\le1/2\). Every permutation of the three edge labels is induced by such a relabeling. If a reference from the witness list satisfies \[\alpha G-LH\succ0,\tag{4}\] the linear map carrying the reference columns to the target columns has squared operator norm at most \(\alpha/L\), by testing (4) on all coefficient vectors. Pulling back target functions to the reference therefore gives \(C(\text{target})^2\le (\alpha/L) C(\text{reference})^2\le 1/L\).

input/tree.txt is a preorder tree rooted at \([0,1/2]^3\). Each + splits all three intervals in half, with children in lexicographic order of lower/upper choices, last coordinate fastest. Each other line certifies one whole closed box.

\begin{itemize}
\tightlist
\item
  o excludes it by a strict violation of order between two coordinates throughout.
\item
  i excludes it by the triangle inequality for the base chord lengths \(\sqrt{2x},\sqrt{2y},\sqrt{2z}\). For upper endpoints \(a,b\) of the first two and lower endpoint \(d\) of the third, the test is \(d>a+b\) and \((d-a-b)^2>4ab\).
\item
  a uses \(x+y+z\le3/40\) at the upper corner. Thus \(\delta=2(x+y+z)/9\le1/60\) throughout.
\item
  Any other line identifies a reference. Check (4) at all eight corners by the exact leading principal minors, independently by positive elimination pivots. The matrix is affine in the coordinates, so positivity follows throughout by convexity. This comparison works even if a corner itself has no geometric realization.
\end{itemize}

There are 158 splits, 614 order exclusions, 39 chord exclusions, 20 narrow boxes and 434 boxes certified by polynomials. Both checkers consume exactly the complete tree. The second uses an integer-indexed stack and checks that the leaf volumes total \(1/8\). All rational comparisons are strict where required. The closed boxes include every boundary. Thus every star is covered, and the reduction proves the strict upper bound. The asymptotic below gives sharpness along shrinking equilateral bases. JL Theorem 3 already gives a lower bound \(C\ge H_A/(2\pi)\) using the altitude from the apex, which tends to one along that sequence. The matching upper bound is the question addressed here.
\section{Independent replacement of the two imported numerical estimates}
We prove the sufficient estimates using the archived moment analysis, independently of the numerical statements in JL:
\begin{itemize}
\item With $V_0(K)$ imposing the four face integrals and the cell integral zero, $C_{V_0}\le297/2000$ at each of the 66 rational reference star shapes. This is not an estimate for the entire enriched family.
\item For the full face-mean space $V(K)$, $C_V^2\le1000/39479$ throughout the unit-path family. This weaker estimate than JL's $0.155$ is sufficient for the sharp theorem.
\end{itemize}
Normalized volume is used throughout this section. The moment-tail step builds on the established orthogonal simplex polynomial decomposition~\cite{aktas}. It includes a proof here, not a truncation assumption.
\subsection{Weighted polynomial tail inequality}\label{weighted-polynomial-tail-inequality}

Write \(v_i\) for the four vertices, \(\xi_i\) for barycentric coordinates and \[
 A(x)=\sum_{i=0}^3\xi_i v_i v_i^T-xx^T
     =\sum_{i<j}\xi_i\xi_j(v_i-v_j)(v_i-v_j)^T.
\] This is a covariance, so \(0\preceq A\preceq I/4\). Indeed each scalar projection onto a unit vector has range at most one, and centering at its midrange bounds its variance by \(1/4\). On a face all contributing differences are tangential. In particular \(A n=0\) there.

Set \(\mathcal L=-\operatorname{div}(A\nabla)\). For a polynomial \(p\) and \(u\in H^1\), \[
 \langle u,\mathcal Lp\rangle=\langle\nabla u,A\nabla p\rangle .
\] In the three free reference coordinates \(\xi=(\xi_1,\xi_2,\xi_3)\) the matrix is \(\operatorname{diag}\xi-\xi\xi^T\) because the affine Jacobian factors cancel. Thus \(\mathcal L\) preserves \(\mathbb P_n\) and its degree-\(n\) part on a homogeneous polynomial of degree \(n\) is \(n(n+3)\) times that polynomial by Euler's identity. Symmetry implies that \(\mathbb P_n\ominus\mathbb P_{n-1}\) is preserved. The difference from that scalar multiple lies in both this orthogonal space and \(\mathbb P_{n-1}\), hence vanishes. This is the ordinary unweighted simplex Jacobi decomposition, cf.~\href{https://doi.org/10.1093/imrn/rns141}{Akta\c{s} and Xu}. The derivation above suffices here.

Let \(p_n\) be the orthogonal components of \(u\) and \(p=\sum_{n=0}^5 p_n\). For every finite \(k\) subtract \(\sum_{n\le k}p_n\) from \(u\) in the nonnegative weighted energy. Using the integration identity gives \[
 \sum_{n\le k} n(n+3)\|p_n\|^2\le \langle\nabla u,A\nabla u\rangle\le \tfrac14\|\nabla u\|^2.
\] Polynomials are dense in \(L^2\) on this compact simplex with volume measure, by continuous approximation and Stone--Weierstrass. Parseval and \(6(6+3)=54\) now give \[
 54\|u\|^2\le \tfrac14\|\nabla u\|^2+\langle p,(54-\mathcal L)p\rangle. \tag{M1}
\] There is no regularity assumption on an eigenfunction, no spectral truncation assumption and no need to differentiate an infinite series.

\subsection{Finite flux test of low-degree terms}\label{finite-flux-test-of-low-degree-terms}

For \(V\) take \(b_j\) to be the degree-five Bernstein basis (56 entries). For \(V_0\) take its 55 differences \(B_j^5-B_0^5\) against the first basis polynomial in lexicographic order. This spans the mean-zero polynomials since the full basis elements have equal means, and \(p\) has the required mean. Write \(p=\sum c_j b_j\). Choose the 144 physical vector polynomials \(Q_i\) specified below, each with constant normal component separately on each face, divergence in \(\mathbb P_5\), and linearly independent. Define \[
 M_{ij}=\langle Q_i,Q_j\rangle,\qquad
 D_{ij}=\langle\operatorname{div}Q_i,b_j\rangle,\qquad
 H_{ij}=\langle b_i,(54-\mathcal L)b_j\rangle .
\] The projection \(p\) need not have zero face means. It is \textbf{u} that cancels the boundary terms. Thus \[
 \langle Q_i,\nabla u\rangle=-\langle\operatorname{div}Q_i,u\rangle=-(Dc)_i,
 \qquad \|\nabla u\|^2\ge c^TD^TM^{-1}Dc
\] by projection onto the vector span. For a proposed squared bound \(s\), put \(t=54s-1/4>0\). The desired finite test is \[
 H/t-D^TM^{-1}D\prec0. \tag{M2}
\] Indeed (M2) implies \(c^THc\le t\|\nabla u\|^2\), including \(c=0\). Apply (M1) to get \(\|u\|^2\le s\|\nabla u\|^2\). This estimate is for every admissible \(H^1\) function.

\subsection{Exact moment matrix construction}\label{exact-moment-matrix-construction}

Translate \(v_0\) to zero and let \(P=[v_1\ v_2\ v_3]\) in the chosen ordering. Use \(Q(P\xi)=Pq(\xi)\). The vector inner product uses \(P^TP\), the divergence is unchanged by similarity of derivative matrices, and reference normal conditions transfer by \(P^{-T}\). Write \(e_0=0\) and \(e_i\) for the three coordinate vectors in reference space. Use \(E_i\) for the four distinct barycentric unit indices.

\begin{itemize}
\tightlist
\item
  For every index \(I\) of degree six, let \(j\) be its first positive coordinate index. For each other \(i\) with \(I_i>0\) take \(q=B_I^6(e_i-e_j)\). Its normal trace is zero on every face, by vanishing or tangency. Its divergence is \(6(B_{I-E_i}^5-B_{I-E_j}^5)\). This gives 140 independent functions by Bernstein independence and independence of the vectors for each fixed \(I\).
\item
  Append three constant coordinate vectors and \(6\xi\). Their four constant face fluxes are independent. Zero trace on each coordinate plane kills all three constants, and zero trace on the last face kills the last coefficient. The divergences are \(0,0,0,18\). This proves \(M\succ0\) for every true reference, independently of any matrix test.
\item
  The common-denominator degree-\(n\) product integral is \(\prod_i\binom{I_i+J_i}{I_i}/[\binom{2n}n\binom{2n+3}3]\). Direct barycentric differentiation gives \[
   \mathcal L B_I^n=n(n+3)B_I^n-n\sum_{i:I_i>0} I_i B_{I-E_i}^{n-1}.
  \] Indeed the full barycentric expression is \(\sum_{ij}\xi_i\xi_j\partial_{ij}+4\sum_i\xi_i\partial_i-\sum_i(\xi_i\partial_{ii}+\partial_i)\) restricted to the simplex, obtained by the chain rule \(\partial_j-\partial_0\) in the three free directions. Elevate the last term via \(n B_J^{n-1}=\sum_k(J_k+1) B_{J+E_k}^n\). This gives the columns in \texttt{setup}. The program stores symmetric upper triangles and forms both row and column differences in \(H\) for \(V_0\).
\end{itemize}

\subsection{Rigorous integer-rounded inertia test}\label{rigorous-integer-rounded-inertia-test}

Consider the symmetric matrix \[
 S=\begin{pmatrix} M & D \\ D^T & H/t\end{pmatrix}.
\] Its first 144 exact pivots are positive by \(M\succ0\). The remaining Schur complement is (M2). We compute successive \textbf{upper bounds in the order of quadratic forms} with Python integers. The grid unit is \(10^{-30}\). Initially floor each entry in grid units and add the full matrix dimension to each diagonal. The entrywise error before the diagonal shift has modulus at most one grid unit. For a symmetric \(k\times k\) error with this bound the quadratic form has modulus at most \((\sum |x_i|)^2\le k\|x\|^2\) in grid units, justifying the shift.

At a pivot of a current upper matrix \(B\), the trailing entries in grid units become \(B_{ij}-\lfloor B_{i1}B_{1j}/B_{11}\rfloor\). Python \texttt{//} floors even with a negative divisor. This differs from the exact Schur update by less than one unit. Again add the remaining dimension on the diagonal. To propagate the bound, a positive scalar pivot gives the Schur form as a \textbf{minimum} over the eliminated coordinate, and a negative one gives it as a \textbf{maximum}. In either case inequality of forms is preserved if the signs match. In the positive phase the exact signs follow from \(M\succ0\). In the negative phase, a negative upper pivot forces the true pivot negative. By induction every successful sign check is sufficient, with no condition-number hypothesis. The negative phase implies (M2) by completing the square. A second way to justify the inertia test is to note that if \(R\preceq U\), every negative subspace for \(U\) is negative for \(R\). Each pivot congruence adds its negative count to that of its Schur complement. Iterating these two facts gives a lower bound on the exact negative count from the rounded negative pivots without assuming entrywise Schur monotonicity or closeness of individual pivots. Since the first 144 exact pivots are positive, the full negative count establishes strict negativity of the lower Schur complement. Grid pivot magnitudes in the evidence describe the computation only, not eigenvalue margins.

\subsection{Independent path cover}\label{independent-path-cover}

For four consecutive vertices \(A,B,C,D\) of a diameter-one unit path define the \textbf{unit} vectors \(p=A-B\), \(q=C-B\), \(r=C-D\). Write \[
 a=1-p\cdot q,\quad b=1-q\cdot r,\quad c=(1-|A-D|^2)/2 .
\] Then \(0\le a,b,c\le 1/2\), because \(|A-C|^2=2a\), \(|B-D|^2=2b\). Reverse the path to ensure \(a\le b\). For \(p,q,r\) the three off-diagonals (12,23,13) are \(1-a,1-b,1-a-b-c\). The last follows by expanding \(|p-q+r|^2\). The determinant is \[
 a(2-a)b(2-b)-(c+ab)^2>0.
\] Conversely these coordinate bounds and strict determinant with \(a,b>0\) give a genuine path from the positive definite unit Gram matrix. For the matrix assembly use \(P=[p\ q\ q-r]\), corresponding to the three vertices from \(B\). Its upper triangle in row order is \((1,1-a,b+c,1,b,2b)\). The edge and vertex representations are related by one fixed invertible change of basis.

Every line \(A_0,B_0,C_0,f\) in \texttt{input/paths.txt} defines a reference at \((A_0,B_0,C_0)/100000\) and proposed squared bound \(s=1000/f\). The list was discovered by a numerical search on a grid of path coordinates. The exact proof needs only this small table. The verifier checks each reference by the preceding matrix test and checks the target family in the edge basis. For reference Gram \(G\) and target Gram \(G'\) the condition is \[
 (f/1000)G-(39479/1000)G'\succ0 .
\] By the affine transfer it gives \(C_{\rm target}^2\le1000/39479\).

The domain \(0\le a\le b\le1/2\), \(0\le c\le1/2\) is a triangular prism, split into three closed simplices by the order of the three coordinates. For each weakly descending coordinate order with \(b\) before \(a\), start at the origin and successively change the named coordinates to \(1/2\). The resulting four vertices span the corresponding simplex by successive coordinate differences. This covers equalities as well. Each split bisects a longest edge into two closed children by replacing one or the other endpoint by the midpoint. An excluded cell with component minima \(a_-,b_-,c_-\) and maxima \(a_+,b_+,c_+\) satisfies \[
 a_+(2-a_+)b_+(2-b_+)\le(c_-+a_- b_-)^2.
\] This contradicts strict positivity throughout since \(a(2-a)\) is increasing on this interval. For every other leaf one and the same reference passes the positive definite test at all four vertices. Affinity extends it throughout. For a symmetric matrix with constant diagonal \(d\) and off-diagonals \(x,y,z\), positivity is equivalent to positivity of \(3d\), \(3d^2-x^2-y^2-z^2\), and \(d(d^2-x^2-y^2-z^2)+2xyz\). These are the nonleading coefficients of \(\det(tI+G)\), a real-rooted polynomial, and positivity rules out any nonnegative root.
\subsection{Frozen finite-check results}
For the 66 enriched star references, the moment matrices are $199\times199$ with 144 positive and 55 negative pivots certified. For the 87 rational path references, the matrices are $200\times200$ with 144 positive and 56 negative pivots certified. The path cover has three closed roots, 392 bisections, 26 impossible leaves and 369 comparison leaves, maximum depth 11; every reference occurs. An independent vertex-basis check gives total parameter volume $1/16$ and checks all 395 leaves. The matrix assembly was independently cross-checked via first derivatives with the covariance and factorial simplex moments: all 3136 low-degree entries, 8064 divergence entries and 62640 mass coefficients agree. These are historical archived checks, not newly executed computations.

The proof of the star reference residual step still uses the 66 supplied polynomial pairs and their star transfer; the moment method supplies their needed coercivity, not a standalone moment bound on all stars. The path estimate is independent of those pairs. Thus paths and all stars are covered, and the strict upper bound follows by stretching reduction. The lower sharp endpoint follows from the next section.

\section{Uniform first correction and characterization of extremizing sequences}
Use the narrow-star notation introduced above. As \(\delta\downarrow0\) through \textbf{any} nondegenerate unit stars, \[4\pi^2 C(K)^2=1-\tfrac34\delta+O(\delta^2),\qquad
2\pi C(K)=1-\tfrac38\delta+O(\delta^2).\] The constants in the remainder are independent of the aspect ratio of the base. In particular the small-angle supremum limit in JL (64) is \(1/(2\pi)\). No FEM bounds enter this result.

\subsection{Upper estimate}\label{upper-estimate}

The right sides of (1) and (2) define a quadratic form in \((X,U,Z)\) whose matrix has block form \[\begin{pmatrix} a & r^T\\ r&D\end{pmatrix},\qquad
a=1-\delta+O(\delta^2),\quad
r=(O(\delta^{3/2}),\sqrt\delta/2+O(\delta^{3/2}))^T,\quad
D=O(\delta).\] Its largest eigenvalue \(m\) tends to 1 by continuity and is separated from the spectrum of \(D\) for small \(\delta\). The first component of its eigenvector cannot vanish. Solving for the other components gives \[m=a+r^T(mI-D)^{-1}r.\] The inverse is bounded, so \(m=1+O(\delta)\). Thus the inverse equals \(I+O(\delta)\), giving \(m=1-3\delta/4+O(\delta^2)\). The energy is exactly the squared Euclidean length of the three input norms. This proves the upper half.

\subsection{Lower estimate independent of the base altitude}\label{lower-estimate-independent-of-the-base-altitude}

Write \(r=|Y|\) for the radius of a random point of the base, \(s=1-r\), \(\mu=Es\). Barycentric interpolation of \(|p_i|^2=1\) gives \(1-r^2=\sum_i \lambda_i|p_i-Y|^2\le6\delta\), so \(s=O(\delta)\) pointwise. By the covariance formula, \(Er^2=|b|^2+\delta/4=1-3\delta/4\), hence \(\mu=3\delta/8+O(\delta^2)\).

Let \(g(t)=\sin(2\pi t)/t\) extended smoothly to 0 and \(\Lambda=4\pi^2\). Then \(g(1)=0\) and \[-(t^2g')'=\Lambda t^2 g,\qquad
\int_0^1t^2g'\,dt=-2\int_0^1 t g\,dt=0.\] Write \(M_0=\int t^2g^2=1/2\), \(A_0=\int t^2(g')^2=\Lambda M_0\). All integrals without endpoints in this note are on \([0,1]\).

Take \(F(x)=g(|x|)\), its affine CR interpolant \(\ell\), and \(u=F-\ell\). Smoothness at 0 follows from the even power series. By zero face averages for \(u\) and the divergence theorem, \[p=\nabla\ell=3\int t^2 E[g'(tr)Y/r]\,dt=O(\delta).\] Indeed \(1/r=1+O(\delta)\) uniformly, and \(g'(tr)=g'(t)+O(\delta)\). The leading term vanishes by the integral just computed. This controls the gradient even for arbitrarily small base altitudes. Matching the base mean gives \(\ell(b)=E g(r)=-\mu g'(1)+O(\delta^2)\), so \(\ell(x)=\ell(b)+p\cdot(x-b)\) is uniformly \(O(\delta)\).

Let \(f(t)=Eu(tY)\). Uniform Taylor expansion, also valid after one \(t\) derivative since \(g\) has bounded derivatives on the interval, gives \[f(t)=g(t)-\mu t g'(t)+\mu g'(1)-(p\cdot b)(t-1)+O(\delta^2).\] Thus \(f-g=O(\delta)\) in \(C^1\) and \(f(1)=g(1)=0\). By integration by parts against \(f-g\), the terms linear in \(f-g\) cancel in \(\int t^2[(f')^2-\Lambda f^2]\). Consequently \[\int t^2(f')^2=\Lambda\int t^2 f^2+O(\delta^2).\] Also \(u(tY)-f(t)=O(\delta)\) pointwise, so its mass \(M=\int t^2 E[u(tY)^2]\) equals \(\int t^2 f^2+O(\delta^2)=M_0+O(\delta)\).

For the energy \(A\) in the same normalization, subtracting the mean gradient changes the integral by \(-|p|^2/3\). Hence \[A=\int t^2 E[(g'(tr))^2]-|p|^2/3
=A_0-2\mu\int t^3g'g''+O(\delta^2).\] The expansion of \(f'\) above and \(\int t^2g'=0\) give \[\int t^2(f')^2=A_0-2\mu\int t^3g'g''-2\mu A_0+O(\delta^2).\] Subtracting yields \(A=\Lambda M+2\mu A_0+O(\delta^2)\). Thus \(\Lambda M/A=1-2\mu+O(\delta^2)=1-3\delta/4+O(\delta^2)\), establishing the matching lower estimate with exactly admissible functions.

For equal apex angles \(\varepsilon\) in radians, \(\delta=2(1-\cos\varepsilon)/3\). The result specializes to \(2\pi C=1-\varepsilon^2/8+O(\varepsilon^4)\). No claim of convergence of the entire spectrum is made.

\subsection{Which sequences approach the supremum?}\label{which-sequences-approach-the-supremum}

As a corollary of the global proof, a sequence of tetrahedra normalized to diameter one has \(C(K_n)\to1/(2\pi)\) if and only if the minimum of its four face diameters tends to zero.

For necessity, perform the stretches of the geometric reduction. The resulting constants approach the same supremum. The uniform path bound and the bound \(C^2\le1/L\) on the polynomial boxes force the stretched shapes eventually into the narrow-star range. The margin from the narrow-star estimate is uniform on every interval \(\eta\le\delta\le1/60\) with \(\eta>0\), because the positive quadratic form there dominates a fixed positive multiple of \(\delta X^2+U^2+Z^2\). Thus \(\delta\to0\), forcing the stretched base diameter to zero. No original edge was longer than its stretched counterpart.

Conversely put a face of shrinking diameter opposite the origin. Eventually a unit edge joins 0 to a vertex \(p\) of that face. Uniformly on the face \(Y=p+o(1)\) and \(|Y|=1+o(1)\). The radial test above works without equal apex lengths. The mean gradient is \(o(1)\) by \(\int t^2g'=0\), and the mean on the base is \(o(1)\) by \(g(1)=0\). Its affine CR interpolant thus has value and gradient \(o(1)\) uniformly. The residual has normalized mass tending to \(M_0\) and energy tending to \(A_0\), by the same volume slicing. Combined with the upper theorem this gives sufficiency.

\section{Verification details, source comparison, and limitations}
\subsection{Three independent arithmetic views of the star witnesses}
The author-side Bernstein-product and ordinary-monomial residual checkers agree on all 66 records. The independent audit evaluates the same polynomials and derivatives at exact rational nodes, using an independently checked signed cubature of Grundmann--Möller type~\cite{gm}. Face integration uses 20 nodes, degree 7 and 36 monomials; volume integration uses 330 nodes, degree 15 and 816 monomials. The flux discrepancy has degree at most 14 and the squared divergence discrepancy at most 12, so these rules cover the required polynomial products. The third checker matched all seven rational fields for every ID with each of the supplied checkers. The minimum $\beta$ is $7537/625000$ and largest ratio of the two sides of residual condition (3) is approximately $0.2275000976$, strictly below $0.228$.

Both supplied checkers consume the full octree. The independent check additionally compares all 3472 corners of the 434 polynomial leaves and reconstructs its own simplicial subdivision of the ordered region: 262 bisections, 6 narrow leaves, 16 excluded leaves and 241 polynomial leaves using 51 references, maximum depth 16. Each split replaces a longest-edge endpoint by its midpoint in one child and the other endpoint in the other child. Its independent chord exclusion uses a common $t>0$ on all cell vertices with $tz>(1+t)(tx+y)$, since $(\sqrt{x}+\sqrt{y})^2\le(1+t)x+(1+1/t)y$. A single reference passes at every vertex of each comparison leaf; no corner-by-corner changing reference is used.

Damaged polynomial and malformed tree records are kept as negative controls. The author retained initially insufficient reference coverage, one earlier rounded-too-close corner failure, one independent checker order-exclusion implementation error and the corrected polynomial radius diagnostic. The final checks pass; negative controls were rejected as expected. The independent matrix check also rejected invalid coefficient counts, face or flux corruptions, noncoercive parameters, invalid Gram matrices, malformed partitions, noninteger inputs and excessively strong moment targets. These tests do not prove that any arbitrary code is free of defects. The analytic deductions and certificate semantics remain reviewable proof obligations.

\subsection{What JL contributes and what was not reproduced}
JL's Theorem~7 gives $C\le0.1598$ on unit stars and $C\le0.155$ on unit paths. Theorem~8 gives the enriched star bound $0.148450841$ on the space with the extra cell-integral constraint. The moment route uses neither statement as a numerical premise. Its path estimate is weaker than JL's and its enriched estimate applies only to the 66 star references. The correct source description is that the main ECR calculation bootstraps its own unknown finite coefficient and closes a contraction using finite covers and subcell diameters below one. The weaker CR estimate gives finiteness. Appendix~B.6 (p.~24) separately uses the CR bound $0.1598$ for pointwise experiments. Neither assumes the sharp conjecture. The original conditional proof and a backup accepting 54 individual recorded CR bounds remain in the private archive, but they are not required by the independent moment replacement.

The archived source examination matched the versioned v1 paper and the public repository at commit \texttt{6b7523c598e9c0aff764a0537761d8c1b290fc73}~\cite{jlrepo}. The repository README reports 73 star and 137 path reference points. JL Appendices~B.4 and~B.5 report 165 and 179 respectively, for 344 CR reference shapes in total. The repository document \emph{Details.pdf} also discusses ECR. The archived review did not locate records matching the full ECR campaign in that checkout. The archive separately checks 210 recorded scalar tests and 10,688 transfer corners, but does not certify the underlying meshes, eigenvalue assembly or numerical factorization. Neither those recorded point bounds nor the source FEM solver results enter the primary proof in this manuscript.

A possible overbroad reading of the source's single-feasible-corner shortcut is unsafe. The archived review gives a positive-definite feasible interior point $(.69,.69,.36)$ in the box $[.6,.7]^2\times[.35,.45]$ of JL path coordinates, where only the corner $(.7,.7,.35)$ meets the indicated linear cap $z\le x+y-1$. Distinct unit-diagonal Gram matrices cannot dominate each other because their difference has trace zero. In the stronger case $z_-=x_++y_+-1$ described in JL Appendix B.5, feasibility forces the singleton corner instead. Missing matching campaign records prevent auditing every use of the rule. This observation is not a counterexample to JL's numerical estimates, and the present proof tests every corner of retained cells.

Liu~\cite[Thm.~3.4]{liu} gives the earlier tetrahedral bound $0.3804h$. The proof of Carstensen and Puttkammer's Theorem~2.1(b)~\cite[pp.~6--7]{cp} applies a scalar CR estimate attributed there to Carstensen, Zhai and Zhang~\cite[Lem.~A.1]{czz}. JL report the resulting three-dimensional coefficient as approximately $0.3311$~\cite[p.~2]{jl}. The whole-boundary or partial-boundary mean condition discussed by Nazarov and Repin~\cite{nr} differs from the four face constraints here. The classical convex Poincar\'e inequality used on the angular face is planar~\cite{pw,bebendorf}. The literature screen was incomplete, especially for the recent JL preprint, and no priority claim is made.

\subsection{Reproducibility and AI assistance}
The supplementary files contain the exact integer coefficients, star tree and path-reference list from the independent audit, together with the standard-library Python rational arithmetic checkers. From the extracted \texttt{anc/} directory, with assertions enabled, run \texttt{python3 check.py results} followed by \texttt{python3 moments.py results}. These reproduce the independent cubature, cover, and moment/inertia verification; their input content is unchanged from the archived review, with text-file extensions adjusted for the repository. The moment method is not a numerical eigensolver or FEM replication.

I designed the AI orchestration, including the research instructions and verification workflow. Two AI-assisted investigations developed the analytic and exact computational arguments, including the independent moment replacement. AI tools assisted with the manuscript and the Lean proof components.

\section*{Lean companion}
The scoped Lean companion checks ten exact named statements: the narrow-star scalar closure of equations (1)--(2) under the stated slicing bounds, the residual positivity test (3), and path and star Gram determinant and exclusion inequalities. The geometry, functional-analytic bridges, moment method, finite coverage certificates, and limiting asymptotic are not formalized end to end.

\section*{Public Lean source and mechanical verification}
The companion contains 10 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q25-tetrahedral-cr-scalar-lean/tree/fed8bef89d67e3b9e3f0f2b65c47a384dcaf1a02}{Lean source} and \href{https://github.com/ZackaryLoevseth/q25-tetrahedral-cr-scalar-lean/actions/runs/52159088606}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.


\begin{thebibliography}{99}
\bibitem{jl} L. Jia and X. Liu, \emph{Sharper Lower Bounds for Laplace Eigenvalues in Three Dimensions via the Crouzeix--Raviart Interpolation Constant}, arXiv:2612.39230v1 (23 December 2026), \url{https://arxiv.org/abs/2612.39230v1}.
\bibitem{jlrepo} L. Jia and X. Liu, \emph{Crouzeix--Raviart interpolation constant on tetrahedra}, \href{https://github.com/xfliu/crouzeix-raviart-interpolation-constant-3d/tree/6b7523c598e9c0aff764a0537761d8c1b290fc73}{repository snapshot of 20 December 2026}, README and \emph{Details.pdf}.
\bibitem{liu} X. Liu, \emph{A framework of verified eigenvalue bounds for self-adjoint differential operators}, Appl. Math. Comput. 267 (2015), 341--355. \href{https://doi.org/10.1016/j.amc.2015.03.048}{doi:10.1016/j.amc.2015.03.048}.
\bibitem{cp} C. Carstensen and S. Puttkammer, \emph{Direct guaranteed lower eigenvalue bounds with optimal a priori convergence rates for the bi-Laplacian}, \href{https://arxiv.org/abs/2105.01505v2}{arXiv:2105.01505v2} (7 March 2022).
\bibitem{czz} C. Carstensen, Q. Zhai and R. Zhang, \emph{A skeletal finite element method can compute lower eigenvalue bounds}, SIAM J. Numer. Anal. 58 (2020), 109--124. \href{https://doi.org/10.1137/18M1212276}{doi:10.1137/18M1212276}. Cited via \cite{cp,jl}.
\bibitem{nr} A. I. Nazarov and S. I. Repin, \emph{Exact constants in Poincar\'e type inequalities for functions with zero mean boundary traces}, \href{https://arxiv.org/abs/1211.2224v3}{arXiv:1211.2224v3} (22 February 2015), abstract.
\bibitem{pw} L. E. Payne and H. F. Weinberger, \emph{An optimal Poincar\'e inequality for convex domains}, Arch. Rational Mech. Anal. 5 (1960), 286--292, \url{https://doi.org/10.1007/BF00252910}.
\bibitem{bebendorf} M. Bebendorf, \emph{A note on the Poincar\'e inequality for convex domains}, Z. Anal. Anwend. 22 (2003), 751--756. \href{https://ems.press/content/serial-article-files/35407}{Theorem~3.2, p.~754}.
\bibitem{aktas} R. Akta\c{s} and Y. Xu, \emph{Sobolev orthogonal polynomials on a simplex}, \href{https://arxiv.org/abs/1111.2994v1}{arXiv:1111.2994v1} (2011), pp.~1--2. \href{https://doi.org/10.1093/imrn/rns141}{doi:10.1093/imrn/rns141}.
\bibitem{gm} A. Grundmann and H. M. M\"oller, \emph{Invariant integration formulas for the $n$-simplex by combinatorial methods} (1978). \href{https://doi.org/10.1137/0715019}{doi:10.1137/0715019}.
\end{thebibliography}
\end{document}